\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}

\newcommand{\spn}[1]{\langle #1\rangle}

\title[Cooper's conjecture on group words]{A counterexample to Cooper's conjecture\\ on group words}
\author{Chris Ozols}
\date{December 24, 2026}

\begin{document}

\begin{abstract}
We give a negative answer to a question of C.~D.~H.~Cooper posed by E.~I.~Khukhro as Problem 6.47 of the Kourovka Notebook. We construct a two-generated group $G$ of infinite exponent and a word $v(x,y)$ such that $x\odot y=v(x,y)$ makes the set $G$ a group $G_v$. A two-variable identity of $G$ fails in $G_v$, so $G_v$ lies outside the variety generated by $G$. Evaluating $v$ in $G_v$ recovers the original multiplication. The counterexample has been checked in Lean~4 assuming an inclusion of verbal subgroups proved by A.~Storozhev. The proofs were found by AI systems, as described in Section~\ref{sec:provenance}.
\end{abstract}

\maketitle

\section{Introduction}

In 1974 C.~D.~H.~Cooper~\cite[p.~223]{Coo} made the conjecture that appears as Problem 6.47 of the Kourovka Notebook~\cite{Kou}.
\begin{quote}
(C.\,D.\,H.\,Cooper). Let $G$ be a group, $v$ a group word in two
variables such that the operation $x \odot y=v(x,y)$ defines the
structure of a new group $G_v=\left< G,\odot \right>$ on the set
$G$. Does $G_v$ always lie in the variety generated by $G$?
\end{quote}
We take $v$ to be a word without parameters. The question asks whether every identity of $G$ holds in $G_v$. The answer is no.

\begin{theorem}\label{thm:main}
There are a group $G=\spn{A,B}$ of infinite exponent and two words $v(x,y)$ and $w(x,y)$ with the following properties.
\begin{enumerate}
\item[(i)] The operation $x\odot y=v(x,y)$ makes the set $G$ a group $G_v$ with the same identity, inverses and powers as $G$.
\item[(ii)] The identity $w(x,y)=1$ holds in $G$ and fails at $(A,B)$ in $G_v$. In particular $G_v$ does not lie in the variety generated by $G$.
\item[(iii)] The value of $v(x,y)$ in $G_v$ is $xy$ for all $x,y\in G$.
\end{enumerate}
\end{theorem}

Cooper~\cite[Theorem~1]{Coo} described the words giving group operations on nilpotent groups of class at most three. In class at most two every such operation has the form $xy[x,y]^r$ for some integer $r$, and the new commutator is $[x,y]^{2r+1}$. Codex \texttt{gpt-6-astra}, M.~Kinyon and J.~Urban~\cite[p.~72]{CKU} proved the positive answer in class at most two by applying this formula to identities written in collected form.

We use two words $w_1,w_2$ constructed by A.~Storozhev~\cite{Sto} in his work on joins of varieties. Both agree with the commutator in groups of class at most two. Using Storozhev's inclusion for their verbal subgroups, we construct a quotient of the free group of rank two in which $w_2=1$ holds and $z=w_1(A,B)$ is central of infinite order. Each value $w_1(g,h)$ is a power of $z$ whose exponent is the determinant of the images of $g,h$ in the abelianization. This makes $xyw_1(x,y)^{-1}$ associative and allows us to compute the new values of both words.

\section{Two words of Storozhev}

Write $[x,y]=xyx^{-1}y^{-1}$. For subgroups $K,L$ of a group, $[K,L]$ denotes the subgroup generated by the $[x,y]$ with $x\in K$, $y\in L$. Let $F$ be the free group on $a,b$, and put
\[
 F'=[F,F],\qquad C=[F,F'],\qquad c=[a,b].
\]
We identify a word $w(x,y)$ with $w(a,b)\in F$. For a group $L$ let $w(L)$ denote the subgroup generated by all values $w(s,t)$ with $s,t\in L$. Homomorphisms send word values to word values, so in particular $w(L)$ is normal in $L$.

\begin{lemma}\label{lem:words}
There are two words $w_1,w_2\in F$ such that, with $W_i=w_i(F)$,
\begin{equation}\label{eq:pair}
 w_1\equiv w_2\equiv c\pmod C,\qquad W_1\cap W_2\le C.
\end{equation}
\end{lemma}
\begin{proof}
In the formulas for Storozhev's words~\cite[p.~288]{Sto} write $\{x,y\}$ for the commutator in his convention. Let $d,n,k$ be positive integers and put $h=10k$. Set
\[
 v_0=(x^d y^d)^d x^d,\qquad
 v_{j+1}=\{v_j^d,x^d\}\quad(0\le j\le 2),\qquad
 w_i=\prod_{s=0}^h \bigl(\{x,y\}^{\eps_s}v_{i+1}^{n+s}\bigr)\quad(i=1,2).
\]
Take the factors in increasing order of $s$. Set $\eps_0=1$ and let $\eps_1,\ldots,\eps_h$ be $k$ copies of
\[
 (+1,+1,+1,-1,+1,+1,-1,-1,-1,-1).
\]
Let $F_\infty$ be free of countably infinite rank and put $U_i=w_i(F_\infty)$. Choose $d,n,h$ sufficiently large as in Storozhev's theorem~\cite[p.~289]{Sto}. The last inclusion in its proof is
\begin{equation}\label{eq:storozhev}
 U_1\cap U_2\le [F_\infty,U_1U_2].
\end{equation}

Both conventions $xyx^{-1}y^{-1}$ and $x^{-1}y^{-1}xy$ give the same element modulo $C$ at $a,b$, since $(ab)^{-1}c(ab)=a^{-1}b^{-1}ab$ and $F'/C$ is central in $F/C$. The words $v_1,v_2$ are commutators, so their powers are central modulo $C$. Thus $v_2,v_3\in C$. Each block of ten signs has sum zero, so both $w_i$ reduce to $c$ modulo $C$.

In particular $w_i\in F'$, so every value of $w_i$ in $F_\infty$ belongs to $F_\infty'$. Thus the right side of~\eqref{eq:storozhev} is contained in $[F_\infty,F_\infty']$. Identify $a,b$ with two members of a free basis of $F_\infty$. Then $W_i\le U_i$. The retraction fixing $a,b$ and sending every other basis element to $1$ fixes $W_1\cap W_2$ pointwise and sends $[F_\infty,F_\infty']$ into $C$. This proves~\eqref{eq:pair}.
\end{proof}

\section{The quotient}

Let $\pi\colon F\to\Z^2$ send $a,b$ to the standard basis vectors $e_1,e_2$, respectively. Write $\det(X,Y)=X_1Y_2-X_2Y_1$ for $X,Y\in\Z^2$. We will use the following group both to compute commutators modulo $C$ and to compare the two multiplications.

\begin{lemma}\label{lem:H}
The set $H=\Z^2\times\Z$ with multiplication
\[
 (X,m)(Y,n)=(X+Y,m+n+\det(X,Y))
\]
is a group of class two, and
\begin{equation}\label{eq:comm}
 [(X,m),(Y,n)]=(0,2\det(X,Y)).
\end{equation}
The group $F'/C$ is infinite cyclic with generator $cC$, and for $s,t\in F$ we have
\begin{equation}\label{eq:det}
 [s,t]\equiv c^{\det(\pi(s),\pi(t))}\pmod C.
\end{equation}
\end{lemma}
\begin{proof}
For three factors with first coordinates $X,Y,Z$, either association adds
$\det(X,Y)+\det(X,Z)+\det(Y,Z)$ to the sum of the three last coordinates, by bilinearity. The identity is $(0,0)$ and the inverse of $(X,m)$ is $(-X,-m)$ since $\det(X,-X)=0$. The two products in opposite orders have equal first coordinates and their last coordinates differ by $2\det(X,Y)$. Multiplying the first product by the inverse of the second gives~\eqref{eq:comm}. Hence $H'$ is central and contains $(0,2)$.

The normal closure of $c$ in $F$ is $F'$, since the quotient by that normal closure is abelian and $c\in F'$. Thus $F'/C$ is generated by $cC$, since this element is central in $F/C$. The homomorphism $\theta\colon F\to H$ sending $a,b$ to $(e_1,0),(e_2,0)$ kills $C$ and sends $c$ to $(0,2)$, of infinite order. It therefore induces an injection on $F'/C$. The first coordinate of $\theta(s)$ is $\pi(s)$ for all $s\in F$, so~\eqref{eq:comm} gives~\eqref{eq:det}.
\end{proof}

Fix any pair $w_1,w_2$ satisfying~\eqref{eq:pair}. Put
\[
 N=W_2(W_1\cap C),\qquad G=F/N,\qquad A=aN,\quad B=bN,\quad z=w_1(A,B).
\]
Both factors of $N$ are normal in $F$. Since $w_i\in F'$, all their values in $F$ lie in $F'$, so $N\le F'$. Thus $\pi$ induces a homomorphism $q\colon G\to\Z^2$ with $q(A)=e_1$, $q(B)=e_2$. This is the abelianization map. Indeed, $A,B$ generate $G$, so every element of $G/G'$ has the form $A^iB^jG'$, and its image $(i,j)$ under the induced map is zero only if $i=j=0$. Put
\[
 D(g,h)=\det(q(g),q(h))\qquad(g,h\in G).
\]

\begin{lemma}\label{lem:G}
The element $z$ is central in $G$, has infinite order and belongs to $\ker q$. For all $g,h\in G$ we have
\[
 w_1(g,h)=z^{D(g,h)},\qquad w_2(g,h)=1.
\]
\end{lemma}
\begin{proof}
Normality gives $[F,W_1]\le W_1$, and $W_1\le F'$ gives $[F,W_1]\le C$. Thus $[F,W_1]\le W_1\cap C\le N$, so the image of $W_1$ is central. Also $q(z)=0$ since $w_1\in F'$. We claim that
\begin{equation}\label{eq:inter}
 W_1\cap N=W_1\cap C.
\end{equation}
Indeed, write $u\in W_1\cap N$ as $u=u_2t$ with $u_2\in W_2$ and $t\in W_1\cap C$. Then $u_2=ut^{-1}\in W_1\cap W_2\le C$, so $u\in C$. The reverse inclusion follows from the definition of $N$. If $z^m=1$ for an integer $m$, then $w_1^m\in W_1\cap N$, so $c^m\in C$ by~\eqref{eq:inter} and~\eqref{eq:pair}. Lemma~\ref{lem:H} gives $m=0$.

Choose lifts $s,t\in F$ of $g,h$. Then $w_2(s,t)\in W_2\le N$, so $w_2(g,h)=1$. The endomorphism of $F$ sending $a,b$ to $s,t$ preserves $F'$ and hence $C$. Applying it to $w_1\equiv c\pmod C$ and using~\eqref{eq:det}, we obtain
\[
 w_1(s,t)\equiv [s,t]\equiv c^{D(g,h)}\equiv w_1^{D(g,h)}\pmod C.
\]
Both end terms belong to $W_1$, so their quotient belongs to $W_1\cap C\le N$. This gives the asserted value of $w_1(g,h)$.
\end{proof}

\section{The change of multiplication}

\begin{lemma}\label{lem:change}
Let $L$ be a group, let $q\colon L\to\Z^2$ be a homomorphism and let $z\in Z(L)\cap\ker q$. Put $D(g,h)=\det(q(g),q(h))$. The operation
\[
 g\odot h=ghz^{-D(g,h)}
\]
makes $L$ a group with unchanged identity, inverses and integer powers. If $u\in F$ satisfies $u\equiv c\pmod C$, then its value $u^\odot(g,h)$ in this group is
\begin{equation}\label{eq:change}
 u^\odot(g,h)=u(g,h)z^{-2D(g,h)}\qquad(g,h\in L).
\end{equation}
\end{lemma}
\begin{proof}
Let $H$ be the group of Lemma~\ref{lem:H}. In $L\times H$ take
\[
 P=\{(g,(q(g),m)):g\in L,\ m\in\Z\}.
\]
This is a subgroup because $q$ and the projection of $H$ onto $\Z^2$ are homomorphisms. Write $(g,m)$ for $(g,(q(g),m))$ in $P$. Then
\[
 (g,m)(h,n)=(gh,m+n+D(g,h)).
\]
The map $\rho\colon P\to L$ given by $\rho(g,m)=gz^{-m}$ is onto and satisfies
\[
 \rho((g,m)(h,n))=ghz^{-m-n-D(g,h)}
                   =(gz^{-m})\odot(hz^{-n}),
\]
since $z$ is central and $q(z)=0$. Thus associativity passes from $P$ to $L$ under $\rho$, and $\rho(1,0)=1$ is the identity. The inverse of $(g,0)$ is $(g^{-1},0)$, and $(g,0)^j=(g^j,0)$ for every integer $j$, since determinants of multiples of $q(g)$ vanish. Applying $\rho$ gives the assertions about inverses and powers.

Evaluate $u$ in $P$ at $(g,0),(h,0)$. Its projection to $L$ is $u(g,h)$. Its projection to $H$ is the value of $u$ at $(q(g),0),(q(h),0)$. Every homomorphism $F\to H$ kills $C$ since $H'$ is central, so this value is the commutator $(0,2D(g,h))$ by~\eqref{eq:comm}. Thus the value in $P$ is $(u(g,h),2D(g,h))$. Applying $\rho$ proves~\eqref{eq:change}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take the words of Lemma~\ref{lem:words} and the group $G=F/N$ constructed above. It is generated by $A,B$ and has infinite exponent by Lemma~\ref{lem:G}. Put
\[
 v(x,y)=xyw_1(x,y)^{-1},\qquad w(x,y)=w_2(x,y).
\]
By Lemma~\ref{lem:G} we have $v(g,h)=ghz^{-D(g,h)}$. Lemma~\ref{lem:change} proves (i) and gives
\[
 w_1^\odot(g,h)=z^{-D(g,h)},\qquad w_2^\odot(g,h)=z^{-2D(g,h)}.
\]
As $D(A,B)=1$, we have $w_2^\odot(A,B)=z^{-2}\ne1$. The groups satisfying $w_2=1$ form a variety containing $G$, so they include every group in the variety generated by $G$. This proves (ii). Finally $q(z)=0$, so multiplication by a power of $z$ is unchanged. Hence
\[
 v^\odot(g,h)=(g\odot h)\odot z^{D(g,h)}=gh,
\]
which proves (iii).
\end{proof}

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
The counterexample has been checked in Lean~4 (version 4.35.0) with Mathlib (commit \texttt{56a00585}) under one hypothesis. The proof uses no axioms besides \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The hypothesis is that there exist natural numbers $d,n,k$ and a choice of commutator convention for which~\eqref{eq:storozhev} holds for the words of Lemma~\ref{lem:words}, with $h=10k$. A Boolean selects either $xyx^{-1}y^{-1}$ or $x^{-1}y^{-1}xy$ throughout those formulas. The join of the normal verbal subgroups in the statement is their product.

Under this hypothesis the formal statement asserts that there exist pairs of words satisfying~\eqref{eq:pair} and that every such pair yields, in any universe, two group structures on the same set. For the original group $G$ there is a surjection $p\colon F\to G$ with kernel $W_2(W_1\cap C)$. The elements $A=p(a)$ and $B=p(b)$ generate $G$, and $z=w_1(A,B)$ is central of infinite order. The word $v=abw_1^{-1}$ gives the second multiplication, preserving identity, inverses and integer powers. Evaluating $v$ again recovers the original product. There is a homomorphism $q\colon G\to\Z^2$ taking $A,B$ to $e_1,e_2$, respectively. With $D=\det(q(g),q(h))$, the values of $(w_1,w_2)$ at $g,h$ in the original and changed groups are $(z^D,1)$ and $(z^{-D},z^{-2D})$, respectively. In particular the formal statement gives $w_2^\odot(A,B)=z^{-2}\ne1$.

Storozhev's inclusion~\eqref{eq:storozhev} is not proved in Lean. The formal statement exhibits the failure of the identity. The deduction that $G_v$ lies outside the variety generated by $G$ is made in the proof of Theorem~\ref{thm:main}. The files are available at \url{https://coldharvest.io/run/90}.

\subsection*{Use of AI}
The mathematics in this paper was produced by AI systems, as follows.
\begin{itemize}
\item Claude Opus 5.5 (Anthropic) wrote notes on the problem: some reductions, a class of nilpotent groups in which the answer should be yes, and a small computer search that found no counterexample. The proof given here does not use them.
\item GPT-6.3 Astra (OpenAI), given those notes, found the counterexample and wrote and criticized the proof in run 90 of ColdHarvest, a public record of AI attempts on open problems. The notes and the proof are both on the page of that run.
\item GPT-6.3 Astra drafted the text of this paper from those sources. Claude Opus 5.6 checked the draft.
\end{itemize}
The author built ColdHarvest and directed the work. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
Hulanicki and \'Swierczkowski~\cite{HS} studied words $v$ for which $xy$ is in turn given by a word in $G_v$, as in Theorem~\ref{thm:main}(iii). They proved that $G_v$ is isomorphic to $G$ if $G$ is periodic and nilpotent of class two~\cite[Theorem~2]{HS}, and they asked whether this holds in general. Kearnes and Szendrei~\cite[Example~2.14]{KSz} gave finite groups for which it does not. Our group is not covered by the theorem in~\cite{HS}. It is not periodic, and its class is not at most two, since then $w_1(A,B)$ and $w_2(A,B)$ would both equal $[A,B]$, whereas $w_1(A,B)=z\ne1$ and $w_2(A,B)=1$.

The positive answer in~\cite[p.~72]{CKU} covers all groups of nilpotency class at most two, finite or infinite. A positive answer for $S_3$ also follows from E.~P{\l}onka's classification of the associative words on $S_3$~\cite[Theorem~3.9]{Plo}. Indeed $v(1,1)=1$, so $1$ is an idempotent and hence the identity in the new group. Of the twelve operations in his list only $xy$ and $yx$ satisfy both unit laws. Seven depend on at most one variable, the two commutator words give $1$ when either argument is $1$, and $x^4y^4$ fails the unit law on a transposition. For the product $yx$, inversion gives an isomorphism to $S_3$ since $(yx)^{-1}=x^{-1}y^{-1}$.

We found no earlier general answer to Problem 6.47 in searches through December 24, 2026, but those searches were not exhaustive. The edition of the Kourovka Notebook dated December 14, 2026 lists the problem without a solution. We would be glad to hear of any work that we missed.

\end{document}